\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[margin=28mm]{geometry}
\usepackage[hidelinks]{hyperref}
\author{requirebuzz}
\date{}

\title{A Sharp Subcritical Transition for Spectral Tur\'an Problems}
\begin{document}\maketitle
\begin{abstract}For a connected bipartite forbidden graph with edge extremal exponent $1+\alpha$, we determine the order of its maximum $p$-spectral radius above $p=1/\alpha$ and the exact leading constant below it. At the threshold we obtain matching powers up to a logarithm.\end{abstract}
\section*{Statement and proof}

Let $F$ be a fixed connected bipartite graph with smaller part $t$, and suppose $\operatorname{ex}(n,F)=\Theta(n^{1+\alpha})$ for $0<\alpha<1$. Necessarily $t\ge2$, since a connected graph with one vertex in its smaller part is a star. For $p>1$, let $\Lambda_p$ maximize $2\sum_{uv\in E(G)}x_ux_v$ over $n$-vertex $F$-free graphs and nonnegative vectors of unit $\ell_p$ norm. Then
\[
\begin{array}{ll}
\Lambda_p=\Theta(n^{1+\alpha-2/p}) & p>1/\alpha,\\
\Lambda_p=(2^{1-2/p}(t-1)^{1-1/p}+o(1))n^{1-1/p}
 & 1<p<1/\alpha.
\end{array}
\]
At equality of the parameters the lower bound is of order $n^{1-1/p}$ and the upper has an additional $(\log(2+n))^{1-1/p}$ factor. Its necessity is not asserted.
\par\smallskip
Order the coordinates decreasingly and pad by zeros to end a dyadic block; write $B_i$ for ranks $2^i,\ldots,2^{i+1}-1$, ending with $B_J$. For $i<j$, choose $2^i$ random vertices from $B_j$; the induced graph with $B_i$ is $F$-free and contains in expectation a fraction $2^{i-j}$ of the cross edges. Therefore $e(B_i,B_j)=O(2^{\alpha i+j})$, also with $i=j$ by the extremal bound. Put $u_0=\|x|_{B_0}\|_p$ and $u_i=\|x|_{B_{i-1}}\|_p$ for $i>0$. Each coordinate in $B_i$ is at most $2^{(1-i)/p}u_i$, and $\sum u_i^p\le2$. The weighted sum is at most a constant times
\[
 \sum_{i\le j}2^{(\alpha-1/p)i+(1-1/p)j}u_i u_j.
\]
For $\alpha>1/p$ both sums are geometric and give the claimed upper bound. The uniform vector on an edge-extremal graph supplies the lower bound. At equality of the parameters, H\"older bounds $\sum_{i\le j}u_i$ by $2^{1/p}(j+1)^{1-1/p}$; summing the geometric outer factor gives the threshold upper bound.
\par\smallskip
For $\alpha<1/p$, split off the first $K=2^I-1$ vertices. Tail--tail edges are bounded by the same sum with $i,j\ge I$, hence by $C2^{(\alpha-1/p)I}n^{1-1/p}$. Head--head edges contribute $O(K^2)$. At most $(|V(F)|-1)\binom Kt$ tail vertices have at least $t$ head neighbors, since any $t$ head vertices have fewer than $|V(F)|$ common tail neighbors. The contribution of these exceptional cross edges is $O_F(K^{t+1})$. For the others, H\"older bounds a head-neighbor sum by $(t-1)^{1-1/p}A^{1/p}$, where $A$ is the head's $p$-mass, and the total tail weight is at most $n^{1-1/p}(1-A)^{1/p}$. Use $A(1-A)\le1/4$, then let $n$ tend to infinity with $I$ fixed and finally send $I$ to infinity. Conversely $K_{t-1,n-t+1}$ is $F$-free by connectedness of $F$. Constant weights with equal $p$-mass on the two parts give
\[
2^{1-2/p}[(t-1)(n-t+1)]^{1-1/p}.
\]
This proves the leading constant and also the threshold lower bound.
\par\smallskip
Taking $p=2$ and the connected bipartite forbiddances in Sections 2.3--2.4 of \emph{A proof of the rational exponents conjecture} (arXiv:2610.18713v1), every rational exponent in $(1/2,1)$ occurs for the ordinary adjacency spectral radius. The edge extremal theorem is an input, not a result of this note.
\par\medskip\noindent AI tools used: ChatGPT.
\end{document}